\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,array}
\usepackage{xcolor}
\definecolor{ink}{RGB}{91,29,52}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Dr Raj Kadiwar},pdftitle={Exact two-power Brauer–Manin thresholds over a fixed function field},pdfsubject={Preprint. Version 1, 2 January 2027.}}

\newsavebox{\formulaBox}
\newlength{\formulaLimit}
\newcommand{\dispeq}[2]{%
  \par\addvspace{7pt}\begingroup\noindent
  \setlength{\formulaLimit}{\linewidth}%
  \if\relax\detokenize{#2}\relax\else\addtolength{\formulaLimit}{-4em}\fi
  \sbox{\formulaBox}{$\displaystyle #1$}%
  \ifdim\wd\formulaBox>\formulaLimit
    \typeout{FITTED \the\inputlineno: \the\wd\formulaBox, limit \the\formulaLimit}%
    \makebox[\linewidth][c]{\resizebox{\formulaLimit}{!}{\usebox{\formulaBox}}}%
  \else\makebox[\linewidth][c]{\usebox{\formulaBox}}\fi
  \llap{#2}\par\endgroup\addvspace{7pt}}
\newcommand{\CorrespondenceEmail}{raj@kadiwar.com}
\newcommand{\ResearcherORCID}{https://orcid.org/0009-0004-8999-0262}
\hypersetup{pdfinfo={AuthorGivenName={Raj},AuthorFamilyName={Kadiwar},AuthorAffiliation={Independent Researcher, London, United Kingdom},AuthorORCID={\ResearcherORCID},AuthorEmail={\CorrespondenceEmail},Version={1}}}
\definecolor{titleInk}{RGB}{14,52,81}
\definecolor{titleSea}{RGB}{0,90,88}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{-24.31pt}
{\small\color{titleSea}\textsc{Preprint}\enspace $\cdot$\enspace Version 1\enspace $\cdot$\enspace 2 January 2027}\par
\vspace{6pt}
{\LARGE\bfseries\color{titleInk}Exact two-power Brauer--Manin thresholds\\over a fixed function field\par}
\vspace{12pt}
{\large\bfseries Dr Raj Kadiwar\par}
\end{center}
\begin{abstract}Over every fixed global function field of odd characteristic, locally soluble genus-one curves of period and index two can have any power of two greater than one as their first obstructing Brauer--Manin level. For any finite list of levels we give quartics on a common twist, with infinitely many choices of twist of one ordinary constant elliptic curve. Every nonempty sum has the least participating level. We compute the entire two-primary Tate--Shafarevich group over a rational subfield and split it off over the prescribed field. A ramification argument and successive Frobenius lifts locate the quartics in this group. At the first obstructing level one locally constant class suffices. The construction includes the field of three elements.\end{abstract}
\section*{1. The obstruction and its first level}
Let $K$ be a global function field with full constant field $k=\mathbb{F}_{q}$ of odd characteristic $p$. For a smooth projective geometrically integral curve $X/K$ with points everywhere locally, use the cohomological Brauer group and put $\mathrm{Br}_{0}X=\mathrm{im}(\mathrm{Br}K\to \mathrm{Br}X)$. Write\par
\dispeq{B_{m}(X)=\{\mkern4mu \alpha \in \mathrm{Br}X\mkern4mu \mid \mkern4mu m\alpha \in \mathrm{Br}_{0}X\mkern4mu \}.}{}
The \emph{threshold at two} is the least $2^{a}$, $a\ge 0$, for which $X(\mathbb{A}_{K})^{{B_{{2^{a}}}(X)}}$ is empty. Orthogonality means vanishing of the sum of local invariants for every class in the indicated group. We also use actual torsion $(\mathrm{Br}X)[2^{a}]$.\par
\textbf{Theorem 1.} There is a marked ordinary elliptic curve $(E,e)/k$, where $e$ has order two, with the following property. Fix a list of positive integers $j_{1},\ldots ,j_{s}$ with repetitions allowed and a finite abelian $2$-group $H$. For infinitely many pairwise nonisomorphic quadratic twists $A/K$ of $E$, the two-primary Tate--Shafarevich group has an abstract direct summand\par
\dispeq{H\oplus \bigoplus _{{i=1}}^{{s}}\mathbb{Z}/2^{{j_{i}}}\mathbb{Z}\mkern4mu \subseteq \mkern4mu \operatorname{Sha}(A/K)[2^{\infty }].}{(1)}
Let $x_{i}$ be the element of order two of the indicated $i$-th cyclic factor. For every nonempty $I\subseteq \{1,\ldots ,s\}$, the sum $x_{I}=\sum _{{i\in I}}x_{i}$ has a quartic model $X_{I}$ of period and index two. With $j=\min _{{i\in I}}j_{i}$, its threshold is \textbf{exactly} $2^{j}$ under both conventions. There exists an adele orthogonal to every class in $B_{{2^{{j-1}}}}(X_{I})$. A single class has exact order $2^{j}$ both in $\mathrm{Br}X_{I}$ and modulo constants. It is constant over each completion and has invariant sum $1/2$ on every adele.\par
The period is the order of the torsor class and the index is the gcd of the degrees of closed points. Models mean smooth projective models throughout. We call such a witness locally constant.\par
Fix $r\ge 1$ with all $j_{i}\le r$ and $2^{r}H=0$. We can take (1) inside the restriction of an explicitly computed finite group of exponent $2^{r}$ over a rational subfield. This group splits off over $K$. We claim no compatibility of the direct factors with a pairing.\par

\section*{What must be measured}
Write $\operatorname{Sha}(A/K)$ for the kernel of localization of $H^{1}(K,A)$ at all places. An element of order two in a factor $\mathbb{Z}/2^{j}\mathbb{Z}$ is divisible by $2^{{j-1}}$ there and by no higher power. This last failure of divisibility is essential. Even if a group contains many copies of $\mathbb{Z}/2^{j}\mathbb{Z}$, each may lie inside a longer cyclic factor.\par
\subsection*{Prior results}
Creutz and Viray \hyperlink{refCV}{[CV, Proposition 4.10]} state a separation of adjacent powers of the period over varying number fields, conditional on finiteness of Tate--Shafarevich groups of elliptic curves. Their argument uses a soluble covering for the lower level and duality for the obstruction. We follow that principle. Creutz \hyperlink{refC}{[C, Proposition 18]} relates divisibility, descent and a locally constant obstruction over number fields for a subgroup defined using torsion in the dual abelian variety. Our lower test concerns the full inverse image of quotient torsion. For curves over global fields, the finite-level comparison of Creutz, Viray and Voloch \hyperlink{refCVV}{[CVV, \S{}2.2]} assumes a degree-one zero-cycle to embed the curve in its Jacobian. That hypothesis fails here.\par
There is a group-theoretic caution in reading the inference following \hyperlink{refCV}{[CV, Lemma 4.11]}. Existence of an element of order $2^{{h+1}}$ and finiteness alone do not give an element of order two in $2^{h}G\setminus 2^{{h+1}}G$. For example, in $G=(\mathbb{Z}/2^{{h+2}}\mathbb{Z})^{2}$ every element of order two lies in $2^{{h+1}}G$, even with a perfect alternating pairing. This concerns only the inference to the required height. The existence statement is a separate question.\par
Biswas and Creutz \hyperlink{refBC}{[BC, Theorem 1.1]} obtain arbitrary finite prime-to-$p$ subgroups over a fixed function field on infinitely many twists, for any fixed constant abelian variety with a nonsupersingular simple isogeny factor. We use their family, their integral Frobenius decomposition, their passage to twists and their odd-degree change of field. Their Theorem 5.6 gives a free summand of a Hom group at a prescribed torsion level for sufficiently divisible parameters. Splitness in $G[2^{j}]$ need not persist in $G$. With finite two-primary groups, unbounded two-power orders yield unbounded thresholds by applying Lemma 2 to the longest cyclic factors.\par
For a different comparison, Kim and Yu \hyperlink{refKY}{[KY, Theorem 2]} prove growth of the number of order-two direct factors for twists over number fields. Biswas, Ramachandran and Samanta \hyperlink{refBRS}{[BRS, Definition 1.3 and Corollary 1.6]} study subgroups capturing an obstruction minimally, including cyclic groups of odd prime order. In that terminology our single class generates a capturing cyclic group. Every proper subgroup passes the lower test.\par
\subsection*{The additional calculation}
We compute the exact image of restriction (\S{}6), the whole two-primary group over the rational field (\S{}8), the last lift of a branch character (\S{}\S{}9--10) and the positions of several classes at once (\S{}11). Over the prescribed field we obtain a split subgroup. Section 12 explains why the distinction matters.\par

\section*{2. Exact height and both Brauer groups}
Over a global function field $F$ of odd characteristic let $A/F$ be elliptic and $G=\operatorname{Sha}(A/F)[2^{\infty }]$. Write $h_{G}(x)=\max \{a\ge 0\mkern4mu \mid \mkern4mu x\in 2^{a}G\}$ when finite. Divisibility here always means divisibility among locally soluble classes.\par
\textbf{Lemma 2.} Suppose $G$ is finite. If $X$ represents an element $x$ of order two and height $j-1$ in $G$, then both thresholds equal $2^{j}$, with the adele and single witness of Theorem 1. These conclusions and the height persist over every finite separable extension of odd degree.\par
\subsection*{Constant adjustments}
\textbf{Proof.} For any positive $m$ the two tests have the same orthogonal set. The global invariant sequence identifies $\mathrm{Br}F$ with the finite-support tuples in $\bigoplus _{v}\mathbb{Q}/\mathbb{Z}$ of sum zero. There are no real places. Divide the nonzero entries by $m$ and correct the resulting sum at one place by an element killed by $m$. Thus $\mathrm{Br}F$ is divisible. If $m\alpha $ is constant, subtracting a constant from $\alpha $ gives an actual $m$-torsion representative. Reciprocity leaves the evaluation sum unchanged.\par
\subsection*{Pulling an entire lower test back to constants}
On two-primary parts Hochschild--Serre and the degree sequence give\par
\dispeq{(\mathrm{Br}X/\mathrm{Br}_{0}X)[2^{\infty }]\mkern4mu \simeq \mkern4mu (H^{1}(F,A)/\langle x\rangle )[2^{\infty }].}{(2)}
Indeed $X$ has a point over a separable closure $F_{s}$. For powers of two its class generates degree-two cohomology with the corresponding roots of unity as coefficients, by trace and invariance under purely inseparable extension. Kummer then gives zero geometric Brauer group at two. Also $H^{3}(F,\mathbb{G}_{m})=0$ by \hyperlink{refADT}{[ADT, I.4.21]} with all places. For $X_{s}=X_{{F_{s}}}$, the degree sequence\par
\dispeq{0\to \mathrm{Pic}^{0}X_{s}\to \mathrm{Pic}X_{s}\to \mathbb{Z}\to 0}{}
sends $1$ to $\pm x$ by the boundary, using the canonical principal polarization to identify the dual of $A$ with $A$. This gives (2) since $H^{1}(F,\mathbb{Z})=0$.\par
Set $m=2^{{j-1}}$ and write $x=my$ in $G$. Pushing the torsor $Y$ of $y$ out by $[m]$ gives a map $Y\to X$. On $\mathrm{Pic}^{0}$ pullback is $[m]$ since translations act trivially. A representative $z$ on the right in (2) for a class of $B_{m}(X)$ need only satisfy $mz\in \langle x\rangle $. This suffices, since $\langle x\rangle \subseteq \langle y\rangle $. The same Picard calculation for $Y$ kills the image of $mz$ modulo $\langle y\rangle $. Thus every such pullback is constant. The image of any one adele of $Y$ therefore passes the full lower test, including $m=1$.\par

\section*{The single obstructing class}
Put $M=2^{j}$. The kernels of the Cassels--Tate pairing on the two-primary groups for $A$ and its dual are their divisible subgroups by \hyperlink{refADT}{[ADT, I.6.9 and I.6.13(a)]}. We take all places and use that two is invertible in $F$. Thus $G$ is perfectly paired with itself by finiteness and the principal polarization. We need no alternation assertion. The left annihilator of $G[M]$ contains $MG$ and has order $|G|/|G[M]|$, so it equals $MG$. Since $x\notin MG$ has order two, some $b\in G[M]$ satisfies\par
\dispeq{\langle x,b\rangle =1/2\mkern4mu \in \mkern4mu \mathbb{Q}/\mathbb{Z}.}{}
\subsection*{Comparison with Brauer evaluation}
Represent $b$ by a degree-zero Picard cocycle on $X_{s}$. Lift it to a Galois 1-cochain $D$ with values in degree-zero divisors. Then $dD$ is principal. Choose a rational-function 2-cochain $f$ with $\mathrm{div}(f)=dD$. Its coboundary is scalar, so $H^{3}(F,\mathbb{G}_{m})=0$ lets us adjust $f$ by scalars to make $df=0$, writing the coefficient law additively.\par
This realizes the inverse edge map of (2) up to overall sign. Indeed the complex $[F_{s}(X)^{\times }\to \mathrm{Div}X_{s}]$ in degrees zero and one computes Zariski cohomology of units by the divisor resolution. Comparison with \'{e}tale cohomology is an isomorphism in degrees zero and one since both compute units and line bundles. In the resulting truncated Hochschild--Serre complex the pair $(f,-D)$ is a total cocycle, using differential $d+(-1)^{i}\mathrm{div}$ in Galois degree $i$. Its generic component is $f$ and its Picard component is $-b$.\par
Locally choose a degree-zero divisor $E_{v}$ whose Picard image has coboundary $b_{v}$, and a function cochain $g_{v}$ with $\mathrm{div}(g_{v})=D_{v}-dE_{v}$. Subtracting the total differential of $(g_{v},-E_{v})$ from $(f_{v},-D_{v})$ leaves $(f_{v}-dg_{v},0)$. Its first entry has zero divisor, so gives a scalar class $c_{v}\in \mathrm{Br}F_{v}$, unique by local solubility. This is the scalar of the homogeneous-space pairing \hyperlink{refPS}{[PS, \S{}3.1]}. Every local point evaluates to $c_{v}$. The invariant sum is the pairing up to sign, hence $1/2$.\par
Poonen and Stoll \hyperlink{refPS}{[PS, \S{}\S{}12.2--12.3, Propositions 32--34]} compare this definition with the Weil pairing construction for orders prime to the characteristic. Let $\tau ,\tau ^{{\prime }}$ represent lifts of $x,b$ to $H^{1}(F,A[M])$ and $H^{1}(F,A^{\vee }[M])$, respectively. Lift $\tau $ to an $A[M^{2}]$-cochain $\sigma $. Locally $\tau _{v}=dP_{v}$ in $A$, so $\rho _{v}=dQ_{v}$ with $MQ_{v}=P_{v}$ has $M\rho _{v}=\tau _{v}$. Using the Weil cup product, choose $d\varepsilon =d\sigma \cup \tau ^{{\prime }}$. The local cocycle is $(\sigma _{v}-\rho _{v})\cup \tau ^{{\prime }}_{v}-\varepsilon _{v}$. This order of subtraction gives zero coboundary, as indicated in \hyperlink{refADT}{[ADT, I.6.9, n. 14]}. Reversing the whole pairing leaves $1/2$ unchanged.\par
The lower test forces exact order $M$ modulo constants, hence also after the constant adjustment. After odd-degree extension, corestriction sends the restriction of $x$ to $x$, so height cannot increase. The lower argument applies to all new classes. Each local invariant of the restricted witness scales by the local degree, so its sum scales by the odd global degree and stays $1/2$. This requires no finiteness over the extension. \(\square\)\par

\section*{3. Choosing the curve and the field}
Fix $k=\mathbb{F}_{q}$ as in Theorem 1. We will make two choices once and for all. First take $t\in K$ for which $K/F$ is separable of odd degree, with $F=k(t)$. On the smooth complete curve of $K$ there are points of any sufficiently large prime degree $\ell $. Indeed the Weil bound gives more points over $\mathbb{F}_{{q^{\ell }}}$ than over $k$. Choose $\ell $ odd. Riemann--Roch gives a function with just that closed point as simple pole. Its degree is $\ell $, and the pole rules out inseparability. Compare \hyperlink{refBC}{[BC, Lemma 3.2]}, credited there to a suggestion of Voloch.\par
Next choose a marked elliptic curve $E/k$ with $e=(0,0)$ and model\par
\dispeq{E\colon \mkern4mu y^{2}=x(x^{2}+ax+b),\mkern4mu \mkern4mu \mkern4mu b(a^{2}-4b)\ne 0.}{(3)}
The marked point is rational of order two. Write $P$ for arithmetic $q$-power Frobenius on $T=T_{2}E$ and $\tau =\mathrm{tr}(P)$. The following choices are used for the whole-group formula.\par
\par\medskip\begingroup\small\centering\setlength{\tabcolsep}{4pt}\begin{tabular}{llp{.4\linewidth}}\toprule \textbf{Field} & \textbf{Trace} & \textbf{Marking}\\
$q\ge 5,\mkern4mu \mkern4mu q\equiv 1\mkern4mu \mathrm{mod}\mkern4mu 4$ & $4$ & Any nonzero $e\in E[2](k)$\\
$q\ge 5,\mkern4mu \mkern4mu q\equiv 3\mkern4mu \mathrm{mod}\mkern4mu 4$ & $4$ & Require $E[2]$ rational, take any $e\ne 0$ in it\\
$q=3$ & $2$ & $a=b=2$, unique nonzero rational $e$\\\bottomrule\end{tabular}\par\endgroup\medskip
For $q\ge 5$ the trace is prime to $p$ and $4<2\sqrt{q}$, so an ordinary curve of trace four exists by \hyperlink{refW}{[W, Theorem 4.1]}. Its group has even order $q-3$. For $q=3$ the displayed choice has two rational points and is ordinary. In (3) we only complete the square and move a root to zero. There is no division by three.\par
\subsection*{Controlling the integral lattice}
For any of the ordinary isogeny classes of even trace $\tau $ used here, start with a member $E_{0}$. Choose $v$ so that $v,w=(P-1)v/2$ are independent on its rational Tate module. Such a vector exists since $X^{2}-\tau X+q$ has distinct roots. In this basis\par
\dispeq{Pv=v+2w,\mkern4mu \mkern4mu \mkern4mu \mkern4mu Pw=((\tau -1-q)/2)v+(\tau -1)w.}{(4)}
The stable lattice they span may be scaled to contain $T_{2}E_{0}$. Its quotient by $T_{2}E_{0}$ is a finite Galois-stable subgroup of $E_{0}[2^{\infty }]$. Dividing $E_{0}$ by this subgroup realizes the lattice, since the inverse image of the new Tate lattice modulo the old one is exactly that kernel. For $\tau =4$ and $q\equiv 3\mkern4mu \mathrm{mod}\mkern4mu 4$ the matrix in (4) reduces to the identity. Thus the required rationality is attainable.\par

\section*{4. Integral Frobenius on the splitting curve}
Let $k^{{\mathrm{alg}}}$ be an algebraic closure of $k$ and $C_{{\mathrm{alg}}}$ denote base change to it. Let $n$ be any positive even integer. Put $Q=q^{n}$, $D=t^{Q}-t$ and\par
\dispeq{C\colon \mkern4mu y^{2}=D,\mkern4mu \mkern4mu \mkern4mu \mkern4mu E_{D}\colon \mkern4mu Y^{2}=X(X^{2}+aDX+bD^{2}).}{(5)}
Let $L=k(C)$, $J=\mathrm{Jac}(C)$, and $\iota $ be the deck involution. Dividing $X,Y$ by $D,D\sqrt{D}$ respectively identifies $E_{D}$ over $L$ with $E$, with descent sign $-1$. As $D^{{\prime }}=-1$, the ramification points are $P_{x}=(x,0)$ for $x\in \mathbb{F}_{Q}$ and the rational point $O$ over infinity. Thus $2g(C)=Q-1$. The Abel map $u\colon C\to J$ based at $O$ satisfies $u\iota =-u$ since every fibre of $t$ is linearly equivalent to $2O$.\par
\textbf{Frobenius calculation of Biswas and Creutz.} We give the argument of \hyperlink{refBC}{[BC, Theorem 5.1, Lemma 5.5 and Corollary 5.3]} in our conventions. Put $\mathcal{O}=\mathbb{Z}_{2}[\zeta ]$ for a primitive $p$-th root of unity $\zeta $, a finite unramified coefficient extension. Translations $t\mapsto t+c$ for $c\in \mathbb{F}_{Q}$ act by pushforward on $T_{2}J$. Over $\mathcal{O}$ their idempotents exist since $Q$ is a unit. Label the eigenspaces by\par
\dispeq{\psi _{v}(c)=\zeta ^{{\mathrm{Tr}(vc)}},\mkern4mu \mkern4mu \mkern4mu v\in \mathbb{F}_{Q},\mkern4mu \mkern4mu \mkern4mu \mathrm{Tr}=\mathrm{Tr}_{{\mathbb{F}_{Q}/\mathbb{F}_{p}}}.}{}
The invariant summand vanishes. The sum of translations factors through the Jacobian of the quotient, the rational $y$-line. The maps $(t,y)\mapsto (s^{2}t,sy)$ for $s^{2}\in \mathbb{F}_{Q}^{\times }$ permute the nontrivial labels transitively. Their summands are therefore free of rank one, by the total rank $Q-1$.\par
Let $\Phi $ be $q$-power Frobenius, acting $\mathcal{O}$-linearly. It sends $v$ to $v^{q}$. Write $\gamma $ for its scalar on label $1$. For a nonzero $v$ of degree $d$ over $k$ use $s^{2}=1/v$ to transport this line to label $v$. Conjugation by $\Phi ^{d}$ replaces $s$ by $s^{{q^{d}}}=\chi _{{q^{d}}}(v)s$, where $\chi $ is the quadratic character of the indicated field. The extra involution acts by $-1$. Consequently\par
\dispeq{\Phi ^{d}|_{v}=\beta _{v}=\chi _{{q^{d}}}(v)\gamma ^{d},\mkern4mu \mkern4mu \mkern4mu \mkern4mu \gamma ^{2}=\chi _{q}(-1)q.}{(6)}
For the last equality the Weil pairing pairs labels $1,-1$ perfectly and $\Phi $ scales it by $q$. The sum of the lines in each orbit has a basis given by one generator and its first $d-1$ Frobenius translates, with the one cyclic relation $\Phi ^{d}=\beta _{v}$. This uses the translation idempotents only. Diagonalizing Frobenius modulo two could lose information when $d$ is even.\par
All Frobenius roots on $J$ have $p$-adic valuation $v_{p}(q)/2$ by (6). Those on $E$ have valuations $0,v_{p}(q)$ by ordinarity. No positive powers match. Every geometric homomorphism $J\to E$ is defined over a finite extension and induces a Frobenius intertwiner there. The Tate module functor is faithful. Thus $\mathrm{Hom}_{{k^{{\mathrm{alg}}}}}(J,E)=0$. By properness and the Albanese property, $E(L)=E(k)$.\par

\section*{5. The map attached to a constant torsor}
Set $S=\operatorname{Sha}(E/L)[2^{\infty }]$ and $G=\operatorname{Sha}(E_{D}/F)[2^{\infty }]$. We need the map, including its transition between torsion levels, in the constant comparison of Milne \hyperlink{refM}{[M, \S{}\S{}2--3]} and \hyperlink{refBC}{[BC, Theorem 2.1 and Corollary 2.2]}. For $m=2^{h}$, $h\ge 1$, it gives\par
\dispeq{S[m]\mkern4mu \simeq \mkern4mu \mathrm{Hom}_{k}(J[m],E[m]).}{(7)}
\textbf{Construction.} At every place of $L$ the Kummer image modulo $m$ is the unramified subgroup. Reduction identifies points modulo $m$ with residue points modulo $m$, by smoothness and invertibility of $m$ on the kernel of reduction. Lang's theorem identifies the latter quotient with the first cohomology of $E[m]$ over the finite residue field.\par
Thus the Selmer group is $H^{1}_{{\mathrm{et}}}(C,E[m])$, since finite \'{e}tale torsors extend precisely when unramified at all closed points of the smooth complete curve. The constant subgroup is $E(L)/m=E(k)/m=H^{1}(k,E[m])$ by Lang. Factoring it out leaves the Galois invariants in $H^{1}_{{\mathrm{et}}}(C_{{\mathrm{alg}}},E[m])$ by Hochschild--Serre and $\mathrm{cd}_{2}k=1$.\par
Over $k^{{\mathrm{alg}}}$, pull $[m]\colon J\to J$ back by $u$ and push the resulting torsor out by a map $J[m]\to E[m]$. This identifies geometric Hom with the last geometric cohomology group. Indeed for coefficients $\mu _{m}$ it is duality for $[m]$, followed by the isomorphism $u^{*}\colon J^{\vee }[m]\to J[m]$ and Kummer on $C_{{\mathrm{alg}}}$. Take components for any finite free $\mathbb{Z}/m\mathbb{Z}$-module of coefficients. The construction is Galois equivariant.\par
In particular, for $\varphi \colon J[m]\to E[m]$ defined over $k$, the corresponding class is the generic fibre of the pullback by $u$ of the following extension of abelian varieties. The kernel is embedded by $y\mapsto [0,y]$.\par
\dispeq{0\to E\to B=(J\times E)/\{(x,-\varphi (x))\mkern4mu \mid \mkern4mu x\in J[m]\}\to J\to 0,}{(8)}
\dispeq{b_{B}\colon B\to J,\mkern4mu \mkern4mu \mkern4mu \mkern4mu [z,y]\mapsto mz.}{}
Multiplication by $2^{{h-1}}$ down to $S[2]$ corresponds to restricting $\varphi $ to $J[2]$, equivalently reducing its Tate matrix modulo two. Indeed the map from the $[m]$-cover to the $[2]$-cover is $[m/2]$ upstairs, and $\varphi $ commutes with multiplication by $m/2$ on the kernels.\par
\textbf{Lift test.} An element of $S[2]$ is divisible by $2^{{h-1}}$ in $S$ exactly when its map lifts through (7) at level $2^{h}$. Any such division point is automatically killed by $2^{h}$. The test takes place in $S$ before determining the subgroup that comes from $F$.\par

\section*{6. The image of restriction is exactly the doubles}
\textbf{Proposition 3.} Using the splitting in (5), restriction induces an isomorphism\par
\dispeq{R\colon \mkern4mu G\mkern4mu \to \mkern4mu 2S.}{(9)}
\textbf{Proof.} The kernel on first cohomology is $H^{1}(\langle \iota \rangle ,E(L)_{{\mathrm{sign}}})=E(k)/2E(k)$ by inflation--restriction. It is detected at infinity. A constant cocycle trivial there is, up to sign, a point plus its conjugate over the local double cover. Reduction by properness at the totally ramified rational point gives a double in $E(k)$. This proves injectivity on $G$ and detects any kernel class which is trivial just at infinity.\par
By (7) and $u\iota =-u$, the ordinary deck action on $S$ is $-1$. With the twist the action is trivial. Restriction after corestriction therefore gives multiplication by two. Both preserve local triviality. This proves $2S\subseteq R(G)$ as in \hyperlink{refBC}{[BC, Lemma 3.1]}.\par
For the converse put $w_{x}=u(P_{x})$. The $Q$ classes $w_{x}$ generate $J[2]$ with the single relation $\sum _{x}w_{x}=0$. Indeed $\mathrm{div}(t-x)=2(P_{x}-O)$, and a relation would make the corresponding subproduct a square up to a geometric constant on $C$. The only squareclasses of $k^{{\mathrm{alg}}}(t)$ killed by adjoining $\sqrt{D}$ are $1,D$. This gives precisely the empty and full subsets and the required rank $Q-1$.\par
Represent $\sigma \in R(G)$ by (8). On its generic fibre over $u$ the map $z\mapsto -z$ covers $\iota $ with the required sign. The given descent must be $z\mapsto T_{0}-z$, as the two data differ by translation by a point of $E(L)=E(k)$. By properness of $B$, a local point at infinity reduces upstairs to $z_{0}\in E(k)$ with $2z_{0}=T_{0}$. Translating coordinates by $-z_{0}$ normalizes descent to negation.\par
At each finite branch orbit a local point now reduces to $b_{x}\in B[2](k(x))$ over $w_{x}$, since conjugation acts trivially on the residue field. Choose one lift per orbit and take its conjugates. Then $c=\sum _{x}b_{x}\in E[2](k)$. Subtract $c$ from every $b_{x}$. Their sum becomes $(1-Q)c=0$ since $Q$ is odd. The sole relation now gives a $k$-section $s\colon J[2]\to B[2]$ of $b_{B}$ on two-torsion. Equivariance suffices since these groups are finite \'{e}tale.\par
Dividing by $s(J[2])$ gives an extension $B^{{\prime }}$ of $J/J[2]\simeq J$ by $E$. Pulling it back by $[2]$ recovers $B$ via $z\mapsto (b_{B}(z),[z])$, an isomorphism on kernel and base. This pullback doubles the extension class by additivity. Evaluation on the generic point of $u$ also respects addition of extensions, by the connecting map to torsors. Pullback of $B^{{\prime }}$ along $u$ has local points by Lang on the residue fibres and smooth lifting. Its generic class doubles to $\sigma $ and is killed by twice the order of $\sigma $. Hence $\sigma \in 2S$. \(\square\)\par

\section*{7. Computing the elementary divisors}
For a nonzero label $v$ of degree $d$, a Frobenius-equivariant map in (7) after extending coefficients to $\mathcal{O}$ is determined on the orbit by its value $z$ on a cyclic generator. The only condition on $z\in (T\otimes \mathcal{O})/2^{h}$ is\par
\dispeq{(P^{d}-\beta _{v}I)z\equiv 0\mkern4mu \mathrm{mod}\mkern4mu 2^{h}.}{(10)}
The matrix is invertible over the fraction field by \S{}4. If its Smith valuations are $b_{1},b_{2}$, this kernel has $\mathcal{O}$-length $\sum _{{i=1}}^{2}\min (h,b_{i})$. Indeed diagonalization by invertible row and column operations reduces the count to the kernel of multiplication by $2^{{b_{i}}}$ modulo $2^{h}$. Equivariance is a kernel condition and commutes with flat scalar extension. As $\mathcal{O}$ is unramified, each $\mathbb{Z}_{2}$ composition factor extends to one $\mathcal{O}$ composition factor. The sum over orbits therefore gives the $\mathbb{Z}_{2}$-length of $S[2^{h}]$. These bounded lengths prove finiteness of $S$. Their successive differences count factors of length at least $h$. Thus we keep each positive $b_{i}$ once per orbit in $S$, and replace it by $\max (b_{i}-1,0)$ in $G$ by (9). No residue-degree multiplier occurs.\par
Write $N=qP^{{-1}}=\tau I-P$ for the conjugate Frobenius operator. Put $\tau _{m}=\mathrm{tr}(P^{m})$. All traces are even, starting with $\tau _{0}=2$. For even $m>0$, $v_{2}(\tau _{m})=1$ by $\tau _{{2i}}=\tau _{i}^{2}-2q^{i}$. For odd $m$, $v_{2}(\tau _{m})=v_{2}(\tau )$ by induction using $\tau _{m}=\tau \tau _{{m-1}}-q\tau _{{m-2}}$. In this section we use the targets of \S{}3.\par
\subsection*{Odd degrees}
Write $\beta =\beta _{v}$. For odd $d$ and $q\equiv 1\mkern4mu \mathrm{mod}\mkern4mu 4$, we have $\beta ^{2}=q^{d}$. The determinant $q^{d}-\beta \tau _{d}+\beta ^{2}=\beta (2\beta -\tau _{d})$ has valuation one since $\tau =4$. For $q\equiv 3\mkern4mu \mathrm{mod}\mkern4mu 4$ we have $\beta ^{2}=-q^{d}$, and the determinant is $-\beta \tau _{d}$, of valuation one for $q=3$ and two otherwise. In the last case $P\equiv I$ and $\beta \equiv 1$ modulo two, the latter by (6). Both valuations are then one. Every odd degree contributes zero to $G$.\par
\subsection*{Even degrees}
Write $d=2^{j}m$ with $j\ge 1$ and $m$ odd. Factoring a difference of powers gives\par
\dispeq{P^{d}+q^{{d/2}}I=P^{{d/2}}\tau _{{d/2}},}{}
\dispeq{P^{d}-q^{{d/2}}I=P^{{d/2}}(P-N)V_{m}\prod _{{i=0}}^{{j-2}}\tau _{{2^{i}m}},}{(11)}
\dispeq{V_{m}=\sum _{{a=0}}^{{m-1}}P^{{m-1-a}}N^{a}.}{}
Indeed $P^{a}+N^{a}=\tau _{a}I$ and $PN=qI$. The product is empty for $j=1$. Since $P\equiv N$ modulo two, $V_{m}$ reduces to $P^{{m-1}}$ and is a unit. In trace four $P-N=2(P-2I)$ is twice a unit. In trace two it is $2(P-I)$. At $q=3$, $\det (P-I)=2$ forces elementary valuations zero and one.\par

\section*{8. The whole group over the rational field}
Combining (6), (10) and (11) gives the following Smith valuations \emph{before} doubling. The sign in the column header is the sign of $\beta $ itself. In particular the column with $+q^{{d/2}}$ uses the difference in (11).\par
\par\medskip\begingroup\small\centering\setlength{\tabcolsep}{4pt}\begin{tabular}{llll}\toprule \textbf{Target} & \textbf{$j=v_{2}(d)$} & \textbf{$\beta =+q^{{d/2}}$} & \textbf{$\beta =-q^{{d/2}}$}\\
Trace four & $1$ & $(1,1)$ & $(2,2)$\\
Trace four & $j\ge 2$ & $(j+1,j+1)$ & $(1,1)$\\
$q=3$ & $j\ge 1$ & $(j,j+1)$ & $(1,1)$\\\bottomrule\end{tabular}\par\endgroup\medskip
For example, in the second row the product in (11) has valuation $2+(j-2)=j$, to which $P-N$ adds one. In the last row the product has valuation $j-1$, and $P-I$ has Smith valuations $(0,1)$.\par
\textbf{Theorem 4.} For the choices of \S{}3 and $r=v_{2}(n)\ge 1$, put $L_{j}=\mathbb{Z}/2^{j}\mathbb{Z}$ for $j\ge 0$, so $L_{0}=0$. Among the nonzero labels of $\mathbb{F}_{Q}$ select exactly the even-degree orbits satisfying\par
\dispeq{\chi _{{q^{d}}}(v)=\varepsilon _{d},\mkern4mu \mkern4mu \mkern4mu \mkern4mu \varepsilon _{d}=\delta _{d}\chi _{q}(-1)^{{d/2}},}{(12)}
where $\delta _{d}=-1$ if $q\ge 5$ and $v_{2}(d)=1$, and $\delta _{d}=1$ otherwise. In particular the quadratic sign is tested in the degree field of the label, even if it becomes a square in the ambient field. For each even $d\mid n$ let $a_{d}$ count selected $q$-Frobenius orbits of degree $d$. Then\par
\dispeq{G\mkern4mu \simeq \mkern4mu \bigoplus _{{d\mid n,\mkern4mu 2\mid d}}(L_{{v_{2}(d)}}\oplus L_{{v_{2}(d)-\eta }})^{{a_{d}}},}{(13)}
where $\eta =0$ for $q\ge 5$ and $\eta =1$ for $q=3$. In particular $G$ has exponent $2^{r}$.\par
\textbf{Proof.} Equations (6) and (12) choose precisely the column contributing a nonzero group after doubling. This gives (13). To count without listing elements, M\"{o}bius inversion gives\par
\dispeq{da_{d}=\sum _{{c\mid d}}\mu (c)(q^{{d/c}}-1)\rho _{c},}{}
with $\rho _{c}=1/2$ for odd $c$ and $\rho _{c}=(1+\varepsilon _{d})/2$ for even $c$. Indeed the quadratic character of $\mathbb{F}_{{q^{d}}}$ on the subfield of index $c$ is the subfield's quadratic character for odd $c$ and trivial for even $c$.\par
For $d=2^{j}$, $1\le j\le r$, all proper subfields lie in the half-degree field and their nonzero elements are squares. The counts of full-degree squares and nonsquares are $(q^{{d/2}}-1)^{2}/2$ and $(q^{d}-1)/2$. Both are positive, proving the exact exponent and occurrence of every length. \(\square\)\par

\section*{9. Identifying individual quartics}
Choose a nonempty set $U$ of selected labels from (12), closed under $q$-power Frobenius and multiplication by $\mathbb{F}_{p}^{\times }$. Multiplication by such scalars preserves both the degree and the quadratic sign since the degree is even. Put\par
\dispeq{j(U)=\min _{{v\in U}}v_{2}([k(v)\colon k]),\mkern4mu \mkern4mu \mkern4mu \mkern4mu f_{U}=\prod _{{\lambda _{U}(x)=1}}(t-x),}{(14)}
where $x$ runs over $\mathbb{F}_{Q}$. Define $\lambda _{U}(x)$ as the parity of the number of distinct lines $[v]\in U/\mathbb{F}_{p}^{\times }$ with $\mathrm{Tr}(vx)\ne 0$. Use the trace from \emph{all} of $\mathbb{F}_{Q}$ to $\mathbb{F}_{p}$, also for labels in a proper subfield. Let $\theta _{v}$ denote the reduction of $\psi _{v}$ in $\kappa =\mathcal{O}/2\mathcal{O}$. Then\par
\dispeq{\lambda _{U}(x)=\sum _{{v\in U}}\theta _{v}(x).}{(15)}
On a line the sum of reduced characters is $p-1=0$ for trace zero, and $-1=1$ otherwise. The characters are independent by orthogonality since $Q$ is odd. Thus $\lambda _{U}$ is nonzero. Each trace test has even weight $(p-1)Q/p$ by nondegeneracy of the trace pairing. Frobenius invariance now makes $f=f_{U}$ monic, squarefree and of positive even degree in $k[t]$.\par
Take the smooth projective model $X_{U}$ of\par
\dispeq{fV^{2}=f^{2}z^{4}-2aDfz^{2}+(a^{2}-4b)D^{2}.}{(16)}
On $E_{D}$ put $w=Y/X$, $h=X-bD^{2}/X$. Then\par
\dispeq{h^{2}=(w^{2}-aD)^{2}-4bD^{2},\mkern4mu \mkern4mu \mkern4mu \mkern4mu 2X=w^{2}-aD+h,\mkern4mu \mkern4mu \mkern4mu \mkern4mu Y=wX.}{}
By the chord rule, translation by $(0,0)$ sends $X$ to $bD^{2}/X$ and negates both $w,h$. Set $(w,h)=(\sqrt{f}z,\sqrt{f}V)$. This gives (16). Its polynomial has four distinct roots since the two roots in $fz^{2}$ are distinct and nonzero by (3). The two choices of square root of $f$ differ by the translation just computed. Thus $X_{U}$ is a torsor under $E_{D}$ with cocycle the quadratic character of $f$ times the marked point $e$. We use the splitting (5) to identify two-torsion, on which the sign acts trivially.\par
On $C$ one has $\mathrm{div}_{C}(f)=2\sum _{{\lambda _{U}(x)=1}}(P_{x}-O)$. The character becomes unramified, so the restriction $\sigma _{U}$ belongs to $S[2]$ by \S{}5. In (7) its map is\par
\dispeq{w_{x}\mkern4mu \mapsto \mkern4mu \lambda _{U}(x)e.}{(17)}
We verify this formula next. Its coordinates are read on the original character lines at level two. A decomposition of the abstract group in (13) alone does not locate a specified class.\par

\section*{10. The last successful lift}
\textbf{Verification of (17).} Geometrically, the Kummer line bundle of $f$ is given by its half-divisor. The duality in \S{}5 identifies its functional with Weil pairing against that class. For completeness, represent a pair of branch points by their difference. Two disjoint pairs pair trivially. After moving infinity off the branch set over $k^{{\mathrm{alg}}}$, the ratios of the corresponding linear functions have divisors twice the differences, and the two cross ratios in the Weil formula agree. Explicitly, for branch coordinates $a,b,c,d$ both evaluations equal $(c-a)(d-b)/((c-b)(d-a))$.\par
For a fixed pair, two other pairs meeting it only at the same endpoint add to a disjoint pair or zero. Hence both give the same pairing. Adding the fixed pair switches endpoints and leaves the value unchanged by alternation. The common value for one intersection must be nontrivial by nondegeneracy, since pairs generate. Thus the additive pairing counts intersections modulo two. The support in (14) is even and omits $O$. Pairing with $\{P_{x},O\}$ gives (17). Constants disappear by Lang's theorem.\par
\textbf{Proposition 5.} The class of (16) lies in $G$, has order two and height $j(U)-1$. Its index is two and both thresholds are $2^{{j(U)}}$.\par
\textbf{Proof.} As a translation module, $J[2]$ is the permutation module on the finite roots modulo their sum by \S{}6. Evaluate (17) on a character vector. By (15) and orthogonality, it is zero off $U$ and a nonzero $\kappa $-multiple of $e$ on every generator with label in $U$. Inversion of labels causes no ambiguity since $-U=U$. In particular $\sigma _{U}\ne 0$.\par
For $v\in U$ write $j=v_{2}(d)$. In trace four (10) is $2^{{j+1}}$ times an invertible matrix on this orbit. For $q=3$ it is $2^{j}$ times an invertible matrix times $P-I$, by (11). Every lift of $e$ is carried by $P-I$ into $2T\setminus 4T$, since a fixed lift modulo four would give a rational half of $e$. This remains true for a nonzero residue scalar multiple after extending coefficients. Scale back by a unit and project to $\mathbb{Z}_{2}$ by a linear retraction of $\mathcal{O}$ preserving $1$. Such a retraction exists since $1$ extends to a $\mathbb{Z}_{2}$-basis.\par
Thus the largest simultaneous lift modulus is $2^{{j(U)+1}}$. Use zero on unsupported orbits. Existence and failure of a lift can both be tested after extension to $\mathcal{O}$, by faithful flatness on the cokernel of reduction of the equivariant Hom groups. By \S{}5, $h_{S}(\sigma _{U})=j(U)$. Hence $\sigma _{U}\in 2S$.\par
By (9) there is a unique locally soluble descent. The torsor (16) is trivial at infinity since $f$ is monic of even degree and thus a square there. Its difference from the soluble descent is in the restriction kernel and trivial at infinity, hence zero by \S{}6. Its height in $G$ is one less since $R(2^{i}G)=2^{{i+1}}S$. The map $z$ has degree two. By the degree sequence in \S{}2 the degree of any closed point is divisible by the period. Thus the index is two. Apply Lemma 2. \(\square\)\par

\section*{11. Finite lists and split summands}
\textbf{Proof of Theorem 1.} Choose $r$ as in \S{}1. Take $n=2^{r}\ell $ through sufficiently large odd primes $\ell $. For each $1\le j\le r$ use degree $d=2^{j}\ell $. There are at least\par
\dispeq{(q^{d}-1)/2-dq^{{d/2}}}{}
elements of degree exactly $d$ and prescribed sign in $\mathbb{F}_{{q^{d}}}$, by removing all proper subfields. Orbits under $q$-power Frobenius and nonzero prime-field scalars have size at most $d(p-1)$. The resulting number of disjoint orbits tends to infinity at each of the finitely many lengths. Each contains a Frobenius orbit supplying a factor of length $j$ in (13).\par
Choose pairwise disjoint such sets $U_{i}$ at the specified $j_{i}$, leaving at every length at least the multiplicity needed for $H$. Let $x_{i}$ be the class of (16) for $U_{i}$. For a nonempty $I$ write $U_{I}=\bigcup _{{i\in I}}U_{i}$. Parity adds, so $f_{{U_{I}}}$ is the product of the $f_{{U_{i}}}$ up to a square. The cocycle calculation shows that $x_{I}$ is represented by $X_{{U_{I}}}$. By Proposition 5,\par
\dispeq{h_{G}(x_{I})=\min _{{i\in I}}j_{i}-1.}{(18)}
Every such sum is nonzero, giving independence. To see that the indicated elements can be placed in distinct direct factors, filter $G[2]$ by\par
\dispeq{W_{j}=G[2]\cap 2^{{j-1}}G,\mkern4mu \mkern4mu \mkern4mu \mkern4mu 1\le j\le r+1.}{}
In $W_{j}/W_{{j+1}}$ the elements with $j_{i}=j$ are independent by (18). Extend them to a basis there and lift the additional vectors to $W_{j}$, keeping the chosen $x_{i}$. The union of these sets is a basis of $G[2]$. For each vector $x$ at level $j$ choose $g$ with $2^{{j-1}}g=x$. This gives a homomorphism to $G$ from the direct sum of one $L_{j}$ per vector. It is injective on two-torsion, hence injective since every nontrivial subgroup of a finite two-group contains an element of order two. The orders agree since $\dim (W_{j}/W_{{j+1}})$ counts the length-$j$ factors of $G$. This proves the desired simultaneous splitting. The unused factors accommodate $H$.\par
For $D=[K\colon F]$, the retraction on two-primary groups is $z\mapsto D^{{-1}}\mathrm{cor}(z)$, using the inverse modulo $2^{r}$ on the output. It even splits off $G$ from the entire Tate--Shafarevich group by projecting to the two-primary part. Lemma 2 and the degree-two map give all assertions for the sums over $K$.\par
It remains to distinguish the resulting twists over $K$.\par

\section*{12. The field extension and a trace-two variant}
\textbf{Distinct twists.} Different $n$ give different geometric branch sets in (5). The quotient of the two quadratic characters is therefore nontrivial on the geometric Galois group of $F$ and remains so over $K$ since the degree after extending constants is still $[K\colon F]$, odd by construction. Here $K$ is regular over $k$. An isomorphism may be made origin-preserving by translation. Over a common splitting field it would give an automorphism of the pointed constant curve $E$ transformed by that quotient character. Such automorphisms are defined over algebraic constants, so the geometric Galois group fixes each of them. This is impossible since $[-1]$ is nontrivial. This proves Theorem 1, including curves with extra automorphisms. \(\square\)\par
\subsection*{Why the full exponent can grow}
Take $n$ even, $M=2^{b}$ with $b\ge 1$, $K=k(s)$, and\par
\dispeq{t=\sum _{{i=0}}^{{M-1}}s^{{q^{{ni}}}},\mkern4mu \mkern4mu \mkern4mu \mkern4mu t^{{q^{n}}}-t=s^{{q^{{nM}}}}-s.}{}
The derivative of $t$ is one and the degree is $q^{{n(M-1)}}$, odd. Theorem 4 applied on the two rational lines gives exponents $2^{{v_{2}(n)}}$ and $2^{{v_{2}(n)+b}}$ for the respective full two-primary groups. The restricted classes retain their heights by Lemma 2. Thus even in this family the exponent of the split group gives no such upper bound on the whole group after base change.\par
\subsection*{One marked trace-two curve for every odd $q$}
\textbf{Corollary 6.} To obtain the explicit thresholds alone, take any trace-two $E/k$ with a rational point $e$ of order two having no rational half. In (12) set $\delta _{d}=1$ for every even $d$, including $v_{2}(d)=1$. Propositions 3 and 5, and the simultaneous conclusions of Theorem 1 for the named classes and $H$, still hold. We make no exponent assertion for this variant.\par
\textbf{Proof.} Trace two exists by \hyperlink{refW}{[W]}. In (4) with $\tau =2$, the first basis vector modulo two is fixed. For every lift the second coordinate after applying $P-I$ is twice an odd number. This produces a marking as required. For any such marking, the trace factors in (11) all have valuation one. The operator on the chosen orbits is $2^{j}$ times an invertible factor times $P-I$. The proof of Proposition 5 for $q=3$ now applies unchanged. Finiteness follows from (10). The independence in the graded groups in \S{}11 supplies as many factors at each length as desired by taking additional disjoint sets for $H$. Continue the filtration until zero and use the actual finite exponent for the retraction.\par
In particular $n=2^{r}$ and the joint orbit under Frobenius and $\mathbb{F}_{p}^{\times }$ of one full-degree label with $\chi _{Q}(v)=\chi _{q}(-1)^{{n/2}}$ suffice for a single threshold $2^{r}$. At $r=1$, $P^{2}-qI=2P(P-I)$ gives the last lift modulo four and failure modulo eight. \(\square\)\par
\textbf{Limit of this variant.} For $q=9$, $n=2$, take (4) in trace two. The off-diagonal entries of $P-I$ are $-4,2$ and both diagonal entries vanish. Hence $2P(P-I)$ has valuations $(2,3)$. Full-degree square labels exist, so the associated factors in $G$ include $L_{2}$ although the marked quartic has threshold two.\par

\section*{13. Testing every order-two class over $F$}
The same calculation gives a criterion without the choice of direction $e$. In this section we use exactly the targets of \S{}3 and work over the rational field. Write $e_{x}\in E[2](k^{{\mathrm{alg}}})$ for a function of $x\in \mathbb{F}_{Q}$ satisfying\par
\dispeq{e_{{x^{q}}}=Pe_{x},\mkern4mu \mkern4mu \mkern4mu \mkern4mu \sum _{x}e_{x}=0.}{(19)}
These are precisely the maps $w_{x}\mapsto e_{x}$ in (7) for $m=2$. Let $\xi $ be the image in $H^{1}(F,E_{D})$ of the following class of $H^{1}(F,E_{D}[2])$, where the sum uses one representative per $q$-Frobenius orbit of the roots.\par
\dispeq{\sum _{{[x]}}\mathrm{cor}_{{k(x)(t)/F}}((t-x)\otimes e_{x}).}{(20)}
Here $k(x)$ is the residue field of the root. The tensor denotes the Kummer character times the point, using $E_{D}[2]=E[2]$. At infinity each $1-x/t$ is a local square in the relevant constant extension. The common character of $t$ multiplies $\sum _{x}e_{x}$ by the projection formula. Thus (20) is trivial there.\par
Over $L$ these characters are unramified after the respective constant extensions. Geometrically the sum expands over all roots. The character of $t-x$ corresponds to $w_{x}$, which pairs nontrivially with $w_{y}$ exactly when $x\ne y$ by \S{}10. Its weighted sum at $w_{y}$ is $\sum _{{x\ne y}}e_{x}=e_{y}$. By (7) the restriction in $S[2]$ is therefore the specified map. This calculation loses only a constant Kummer class, whose image vanishes by Lang.\par
\textbf{Criterion.} Assume the function is nonzero. For $v\in \mathbb{F}_{Q}^{\times }$ form $z_{v}=\sum _{x}\theta _{v}(x)e_{x}$ in $E[2]\otimes _{{\mathbb{F}_{2}}}\kappa $. Ignore zero vectors. Assign the following lift exponents $b_{v}$ and take $b=\min _{v}b_{v}$.\par
\par\medskip\begingroup\small\centering\setlength{\tabcolsep}{4pt}\begin{tabular}{p{.74\linewidth}l}\toprule \textbf{Case for a nonzero Fourier vector} & \textbf{$b_{v}$}\\
Orbit excluded by (12), including odd degree & $1$\\
Selected, $j=v_{2}(d)$, and either $q\ge 5$ or $(P-I)z_{v}=0$ & $j+1$\\
Selected, $j=v_{2}(d)$, $q=3$ and $(P-I)z_{v}\ne 0$ & $j$\\\bottomrule\end{tabular}\par\endgroup\medskip
Indeed these vectors test the cyclic generators up to units and label inversion, which leaves the degree and the even-degree sign unchanged. Equation (19) forces the coefficient at the trivial character to vanish. The table in \S{}8 gives the last lift using (10). At $q=3$ the fixed line modulo two is spanned by $e$, so \S{}10 handles that line and all other vectors lose one level. By (9) and the kernel test at infinity, $\xi $ is locally soluble exactly when $b\ge 2$. Then its height is $b-2$ and its threshold $2^{{b-1}}$. Every nonzero element of $G[2]$ occurs uniquely in this description by injectivity of restriction and (19).\par

\section*{14. The first level in characteristic three}
For $q=3^{a}$ the Weierstrass model (3) retains the quadratic term, $D^{{\prime }}=-1$, and the character argument is valid since three is a unit at two. For $a\ge 2$ the trace-four construction is ordinary. For every $a\ge 1$ the trace-two variant works. In that variant the sign for $n=2$ is $\chi _{q}(-1)=(-1)^{a}$. For $n=2^{r}$ with $r\ge 2$ it is positive.\par
\textbf{The smallest example.} Let $q=3$, $n=2$, $E\colon y^{2}=x(x^{2}+2x+2)$. The only rational points are infinity and $(0,0)$. In $\mathbb{F}_{9}$ take $\omega ^{2}=-1$ and $v=1+\omega $. Its norm is $2$, so it has degree two and is a nonsquare. The two signs in (6) give $\beta _{v}=+3$. For $x=c+d\omega $ the two trace tests for the orbit of $v$ and its scalar multiples are $2(c-d),2(c+d)$. Exactly one is nonzero precisely when $cd\ne 0$, giving the four elements with $x^{4}=-1$. Thus (16) is\par
\dispeq{f=t^{4}+1,\mkern4mu \mkern4mu \mkern4mu D=t^{9}-t,\mkern4mu \mkern4mu \mkern4mu fV^{2}=f^{2}z^{4}+2Dfz^{2}+2D^{2}.}{}
Here $P^{2}-3I=2P(P-I)$, and $e$ has no rational half. The last lift is modulo four. The height over $F$ is zero and the threshold is two.\par
\subsection*{Direct check at every place}
At infinity $f$ is a square. At a finite root of $D$ where $f$ is a unit, its residue is $1$ at zero and $2$ elsewhere. In the first case $f$ is a local square. In the second use $z=0$ and the fact that $2/f$ is a local square.\par
At a root $x$ of $f$ the residue field is $\mathbb{F}_{9}$. The unit $s=f/D=1/(t(t^{4}-1))$ reduces to $x^{{-1}}$, a nonsquare. With $V=0$ divide by $D^{2}$ to obtain $(sz^{2})^{2}+2sz^{2}+2=0$. Its roots in $sz^{2}$ are $-1\pm \omega $, both nonsquares of norm $2$. Their quotients by the residue of $s$ are squares. A nonzero simple root in $z$ therefore lifts. Elsewhere the quartic has smooth good reduction and Lang's theorem and Hensel's lemma apply.\par
\subsection*{Why both actions on labels matter}
Frobenius alone has orbit $\{1+\omega ,1-\omega \}$ and misses both negatives. The joint orbit consists of all four labels. Summing over both lines gives a binary function by (15), while a sum over just the two Frobenius conjugates at $x=1+\omega $ gives $1+\theta _{{1-\omega }}(1+\omega )$, outside $\mathbb{F}_{2}$. Formula (13) counts two Frobenius orbits, each contributing $L_{1}$, so $G\simeq L_{1}^{2}$.\par
\subsection*{The next twist}
At $n=4$ there are still two selected degree-two orbits. In degree four there are 40 nonzero squares in $\mathbb{F}_{{81}}$, of which eight lie in $\mathbb{F}_{9}$. The other 32 give eight selected orbits. Thus (13) gives $L_{1}^{{10}}\oplus L_{2}^{8}$. Each degree-two orbit contributes $L_{1}$ and each degree-four orbit contributes $L_{1}\oplus L_{2}$. We can see both heights in specific quartics.\par

\section*{Two levels on the same twist}
Use the same marked curve over $\mathbb{F}_{3}$, with $n=4$ and $D=t^{{81}}-t$.\par
In $\mathbb{F}_{{81}}$ take $u^{4}+u+2=0$. This polynomial has no linear or quadratic factor since $u^{9}-u$ reduces to $u^{3}+u^{2}$, coprime to it. Set\par
\dispeq{a_{0}=1+2u+u^{2}+u^{3},\mkern4mu \mkern4mu \mkern4mu \mkern4mu b_{0}=u^{2}.}{}
We have $a_{0}+a_{0}^{3}=2$ and $a_{0}^{4}=-1$, so $a_{0}$ has degree two and is a nonsquare in $\mathbb{F}_{9}$, although it is a square in $\mathbb{F}_{{81}}$. The label $b_{0}$ is a square of degree four. Both pass (12). Write $U,V$ for their disjoint joint orbits under Frobenius and $\mathbb{F}_{3}^{\times }$.\par
\par\medskip\begingroup\small\centering\setlength{\tabcolsep}{4pt}\begin{tabular}{llll}\toprule \textbf{Labels} & \textbf{Number of labels} & \textbf{Degree of the polynomial (14)} & \textbf{Threshold}\\
$U$ & 4 & 36 & 2\\
$V$ & 8 & 24 & 4\\
$U\cup V$ & 12 & 28 & 2\\\bottomrule\end{tabular}\par\endgroup\medskip
Here is a check independent of enumerating all 81 inputs. The first two trace forms, labelled by $a_{0},a_{0}^{3}$, are independent, so exactly one is nonzero on $4\cdot 9$ inputs. The four conjugates of $b_{0}$ sum to zero. The first three are $u^{2},u^{2}-u^{3},u^{3}-u$, independent with zero constant term. Thus their four trace values run over all tuples of sum zero, three times each. Odd weight means exactly three equal nonzero entries and one zero, giving $8\cdot 3$ inputs.\par
Moreover $b_{0}+b_{0}^{9}=a_{0}^{3}-a_{0}$. In each of these eight tuples the first and third entries have nonzero sum. The two trace values from $U$ therefore have prescribed nonzero difference, with all three choices possible since $a_{0}$ is independent of the three displayed conjugates of $b_{0}$. Exactly two choices have one zero. Thus the supports meet in 16 points. Their symmetric difference has size $36+24-32=28$. The thresholds follow from Proposition 5.\par
\subsection*{A failed sign over five elements}
Take $q=5,n=2$ and $E\colon y^{2}=x^{3}+2x$ of trace four. The six nonsquare label orbits give $L_{1}^{{12}}$. For $\omega ^{2}=2$ the degree-two label $1+\omega $ has norm $-1$, a square. Now $\beta =5$ and $P^{2}-5I=2P(P-2I)$ is twice a unit, so the nonzero direction fails to lift modulo four.\par
For $x=c+d\omega $ the two lines test $c\pm 2d$. The support has $c=\pm 2d\ne 0$, giving $f=t^{8}-t^{4}+1$ in (14). At $t=2+\omega $ the functions $f,D$ have simple zeros and $s=f/D$ reduces to $-f^{{\prime }}(2+\omega )=3$. After dividing (16) by $D^{2}$ the right side $s^{2}z^{4}+2$ is a unit for integral $z$ since $2$ is no fourth power in $\mathbb{F}_{{25}}$. For a pole its valuation is $4\mathrm{ord}(z)$. Both contradict the odd valuation on the left. At infinity in $z$ one would need $f$ square. There is no local point.\par

\smallskip\noindent\textbf{Notation.} The notation \(\operatorname{Sha}\) denotes the Tate--Shafarevich group.

\section*{Contributions and AI use}
\begingroup\hyphenpenalty=10000\exhyphenpenalty=10000\emergencystretch=1.5em
\noindent Dr Raj Kadiwar initiated and directed the research programme, established its objectives and commissioned independent critical assessments of the mathematical arguments.\par
\smallskip\noindent OpenAI Codex developed the ramification argument, quartic constructions and simultaneous examples. GPT-6 developed the adapted-basis proof of simultaneous splitting and drafted the manuscript. Separate Codex investigations, including reviews using GPT-6.3 Astra, examined descent, field extensions, duality, sign conventions and explicit examples.\par
\smallskip\noindent The family and integral calculation in Section 4 are due to Biswas and Creutz \hyperlink{refBC}{[BC]}. Their respective contributions and use of AI are documented in \hyperlink{refBC}{[BC, p.~3]}.\par
\smallskip\noindent The author has reviewed the manuscript but has not personally verified every technical proof. Independent specialist verification and full formal verification remain outstanding.
\par\endgroup

\section*{References}
\par\smallskip\noindent\hypertarget{refBC}{}\textbf{[BC]}~M. Biswas and B. Creutz. \emph{Arbitrary finite subgroups of Tate--Shafarevich groups over function fields.} \href{https://arxiv.org/abs/2612.19829v1}{arXiv:2612.19829v1} (12 December 2026). Theorem 1.1, Theorem 2.1, Corollary 2.2, Lemmas 3.1--3.2, Proposition 3.3 and \S{}\S{}5--6.\par
\par\smallskip\noindent\hypertarget{refBRS}{}\textbf{[BRS]}~M. Biswas, D. C. Ramachandran and B. Samanta. \emph{Pullback Method with Applications to Severi--Brauer Fibrations.} \href{https://arxiv.org/abs/2410.15125v4}{arXiv:2410.15125v4} (10 February 2026). Definition 1.3 and Corollary 1.6.\par
\par\smallskip\noindent\hypertarget{refC}{}\textbf{[C]}~B. Creutz. \emph{There are no transcendental Brauer--Manin obstructions on abelian varieties.} \href{https://arxiv.org/pdf/1711.01541v3#page=9}{arXiv:1711.01541v3} (26 April 2018), \S{}5, Proposition 18. \href{https://doi.org/10.1093/imrn/rny098}{Published article}.\par
\par\smallskip\noindent\hypertarget{refCV}{}\textbf{[CV]}~B. Creutz and B. Viray, with an appendix by A. N. Skorobogatov. \emph{Degree and the Brauer--Manin obstruction.} Algebra \& Number Theory 12 (2018), 2445--2470. \href{https://msp.org/ant/2018/12-10/ant-v12-n10-p06-p.pdf#page=15}{Proposition 4.10 and Lemma 4.11, pp. 2457--2458}. See also \href{https://arxiv.org/abs/1703.02187v3}{arXiv:1703.02187v3}.\par
\par\smallskip\noindent\hypertarget{refCVV}{}\textbf{[CVV]}~B. Creutz, B. Viray and J. F. Voloch. \emph{The d-primary Brauer--Manin obstruction for curves.} \href{https://arxiv.org/abs/1711.00569v1}{arXiv:1711.00569v1} (2 November 2017), \S{}2.2, Lemma 2.4 and Corollary 2.5.\par
\par\smallskip\noindent\hypertarget{refKY}{}\textbf{[KY]}~M. Kim and M. Yu. \emph{Growth of Tate--Shafarevich groups under quadratic twists.} \href{https://arxiv.org/abs/2612.30264v1}{arXiv:2612.30264v1} (18 December 2026), Theorem 2.\par
\par\smallskip\noindent\hypertarget{refM}{}\textbf{[M]}~J. S. Milne. \emph{The Tate--\v{S}afarevi\v{c} group of a constant abelian variety.} Invent. Math. 6 (1968), 91--105. \href{https://www.jmilne.org/math/articles/1968b.pdf#page=7}{\S{}2, Corollary 3 and \S{}3, Lemma 1}. See the \href{https://www.jmilne.org/math/articles/1968b.html}{author's note}.\par
\par\smallskip\noindent\hypertarget{refADT}{}\textbf{[ADT]}~J. S. Milne. \emph{Arithmetic Duality Theorems.} Second edition, BookSurge, 2006. \href{https://www.jmilne.org/math/Books/ADTnot.pdf#page=90}{I.6, Theorem 6.13(a)}. See I.4.21, I.6.9 (n. 14), I.6.11. See also the \href{https://www.jmilne.org/math/Books/add/ADT2006.pdf}{addenda} revised 26 October 2025.\par
\par\smallskip\noindent\hypertarget{refPS}{}\textbf{[PS]}~B. Poonen and M. Stoll. \emph{The Cassels--Tate pairing on polarized abelian varieties.} Ann. of Math. (2) 150 (1999), 1109--1149. \href{https://arxiv.org/abs/math/9911267v1}{arXiv:math/9911267v1}, \S{}\S{}3.1, 12.2--12.3. \href{https://mathe2.uni-bayreuth.de/stoll/papers/sha.pdf}{Corrected copy} (23 August 2014).\par
\par\smallskip\noindent\hypertarget{refW}{}\textbf{[W]}~W. C. Waterhouse. \emph{Abelian varieties over finite fields.} Ann. Sci. \'{E}cole Norm. Sup. (4) 2 (1969), 521--560. \href{https://www.numdam.org/article/ASENS_1969_4_2_4_521_0.pdf#page=17}{Theorem 4.1}.\par
\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\footnotesize\raggedright
\textsc{Dr Raj Kadiwar}\enspace\textperiodcentered\enspace Independent Researcher, London, United Kingdom\par
\href{mailto:\CorrespondenceEmail}{\CorrespondenceEmail}\enspace\textperiodcentered\enspace
\href{\ResearcherORCID}{ORCID 0009-0004-8999-0262}\par
\smallskip
This preprint and its \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material is excluded.\par
\end{minipage}
\end{document}